%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Finite rotations and fractional chromatic attainment},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 52C10, 05C15, 05C72, 11D61},
  pdfkeywords={fractional chromatic number, discrete Pompeiu problem, translational tiling, forbidden configurations, rotations}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\one}{\mathbf 1}

\newcommand{\cT}{\mathcal T}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Finite rotations and fractional chromatic attainment]{Finite rotations and fractional chromatic attainment}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 27, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $10$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only, and $5$ more are proved in Lean given Evertse, Schlickewei and Schmidt (2002), Theorem~1.1; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/finite-rotations-and-fractional-chromatic-attainment}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
The finitary fractional chromatic number of a graph on $\mathbb{R}^d$ is a supremum over finite sets. We determine when a nonempty finite set attains it, for graphs and hereditary families containing all singletons, both invariant under translations and a closed group $K$ of orthogonal matrices. Let $P$ project orthogonally onto the space $V$ fixed by the identity component of $K$. If only translates of $K$-images of one set $X$ of $n\ge2$ points are excluded, the value $n/(n-1)$ of $X$ is the supremum exactly when $P$ is injective on $X$ and one subset of $V$ tiles $V$ with all $K$-images of $P(X)$. If $V=\{0\}$, no invariant graph with an edge attains it, and $n$-point sets outside the family have bounded enlargements with uniform loss for fixed $n$ and $K$. If $V\ne\{0\}$, some invariant graph with an edge attains it on a finite clique. The tool is a translation identity at finitely many computable angles. It rests on a theorem of Evertse, Schlickewei and Schmidt. Companion page and archive: \url{https://mathdiscoveries.org/results/finite-rotations-and-fractional-chromatic-attainment}.
\end{abstract}

\maketitle

\section{When is the bound of a finite set exact?}\label{sec:intro}

Take a triple \(X\subset\R^3\) of heights \(h_1,h_2,h_3\). Legal sets avoid translates of rotations of \(X\) about the vertical axis. Deleting a uniformly random point gives optimal coverage \(2/3\) on \(X\). A random legal set covers each point of space with probability at least \(2/3\) exactly when the three translates \(B-h_i\) partition the line for some \(B\subset\R\) (Theorem~\ref{thm:tiling}). For heights \(0,1,2\) take \(B=3\Z+[0,1)\). For \(0,1,3\) no tile exists. Both triples have fractional chromatic number \(3/2\). The supremum equals \(3/2\) for the first and exceeds it for the second. With all rotations allowed, no triple admits a random legal set covering each point of space with probability at least \(2/3\) (Theorem~\ref{thm:enlarge}).

\emph{Finitely many rotations.} For \(v\in\R^d\) let \(T_v\) be the translation operator \((T_vf)(z)=f(z+v)\) on the functions \(f\colon\R^d\to\C\). They are linearly independent, and their finite combinations \(B=\sum_vc_vT_v\) with distinct \(v\) form a commutative algebra \(\cT_d\). We put \(\|B\|_1=\sum_v|c_v|\), and \(\pi(B)=\sum_vc_v\pi(v)\) for a representation \(\pi\) of the additive group \(\R^d\). A trigonometric polynomial of degree at most \(M\) with matrix values is a function \(R(\theta)=P+\sum_{m=1}^M(\cos(m\theta)\,R_m^c+\sin(m\theta)\,R_m^s)\) with real \(d\times d\) matrices \(P,R_m^c,R_m^s\). Its \emph{mean} is \(P\). A \emph{trigonometric polynomial curve} in a set of matrices has all its values in the set.

\begin{theorem}[Finitely many rotations determine the mean]\label{thm:rotations}
Let \(n,M\ge1\). There are integers \(L,D\ge1\), angles \(\theta_1,\dots,\theta_L\) with algebraic sines and cosines and a rational number \(C>0\), all computable from \(n\) and \(M\), with the following property. Let \(d\ge1\), let \(R\) be a trigonometric polynomial of degree at most \(M\) with values in the real \(d\times d\) matrices and with mean \(P\), and let \(x_1,\dots,x_n\in\R^d\) and \(a_1,\dots,a_n\in\C\). Put
\[
 Q=\sum_{j=1}^na_jT_{Px_j},\qquad Q_i=\sum_{j=1}^na_jT_{R(\theta_i)x_j}\quad(1\le i\le L).
\]
Then there are \(B_1,\dots,B_L\in\cT_d\) with
\[
 Q^D=\sum_{i=1}^LB_iQ_i,\qquad \sum_{i=1}^L\|B_i\|_1\le C\Bigl(\sum_{j=1}^n|a_j|\Bigr)^{D-1},
\]
where \(0^0=1\). The \(B_i\) are given by formulas that depend only on \(n\) and \(M\), in which each term is a rational multiple of a monomial of degree \(D-1\) in the \(a_j\), times a translation by an integer combination of the vectors \(Px_j\) and \(R(\theta_k)x_j\). Moreover:
\begin{enumerate}
\item If \(P=0\) and \(\sum_ja_j\ne0\), then every function \(f\colon\R^d\to\C\) is determined by \(Q_1f,\dots,Q_Lf\).
\item For every unitary representation \(\pi\) of the additive group \(\R^d\) on a complex Hilbert space, continuous or not, a vector that is annihilated by all \(\pi(Q_i)\) is annihilated by \(\pi(Q)\).
\end{enumerate}
\end{theorem}

\emph{Legal sets.} Fix a closed subgroup \(K\subset\mathrm O(d)\) with identity component \(K^0\). Let \(P\) project orthogonally onto \(V=\Fix(K^0)\). An \emph{eligible family} \(H\) of finite subsets of \(\R^d\) contains all singletons, is closed under subsets and satisfies \(A\in H\iff z+kA\in H\) for all \(z\in\R^d,k\in K\). A set is \emph{\(H\)-legal} if all its finite subsets belong to \(H\). For finite nonempty \(S\) put \(\alpha_H(S)=\max_A|A|\), \(\beta_H(S)=\min_w\max_A\sum_{x\in A}w(x)\) and \(\chi_{f,H}(S)=1/\beta_H(S)\), over legal \(A\subseteq S\) and probability weights \(w\) on \(S\). Minimizers are \emph{optimal}. By duality \(\beta_H(S)\) is the largest \(p\) for which a random legal subset covers each point with probability at least \(p\). The reciprocal of \(\chi_{f,H}(\R^d)=\sup_S\chi_{f,H}(S)\) gives the same coverage bound on space (Section~\ref{sec:attain}, Step~1). For a simple graph on \(\R^d\) invariant under translations and \(K\), finite independent sets form an eligible family, and for finite \(S\) the number \(\chi_{f,H}(S)\) is, by the same duality, the usual fractional chromatic number of the induced graph \cite{su}. As in \cite{mrvz} we call \(\chi_{f,H}(\R^d)\) the \emph{finitary} fractional chromatic number of the graph. For an infinite graph the infimum of \(a/b\) over all \(a{:}b\)-colorings is no less.

\begin{theorem}[Attainment]\label{thm:attain}
Let \(H\) be an eligible family, let \(X=\{x_1,\dots,x_n\}\) be a finite nonempty set and let \(a\) be an optimal weight on \(X\). Then \(\chi_{f,H}(X)=\chi_{f,H}(\R^d)\) if and only if there is an \(H\)-legal set \(A\subset\R^d\) with
\begin{equation}\label{eq:sat}
 \sum_{j=1}^na_j\one_A(z+gPx_j)=\beta_H(X)\qquad\text{for all }z\in\R^d,\ g\in K.
\end{equation}
If \(\chi_{f,H}(X)=\chi_{f,H}(\R^d)\), then one set \(A\) satisfies \eqref{eq:sat} for all optimal weights \(a\) on \(X\) at once.
\end{theorem}

\begin{theorem}[One forbidden configuration]\label{thm:tiling}
Let \(X\) be a set of \(n\ge2\) points in \(\R^d\), and let \(H_X\) be the family of the finite sets that contain no set \(z+kX\) with \(z\in\R^d\) and \(k\in K\). Then \(\chi_{f,H_X}(\R^d)=\chi_{f,H_X}(X)=n/(n-1)\) if and only if \(P\) is injective on \(X\) and there is one set \(B\subset V\) such that for every \(g\in K\) the translates \(B-gPx\), \(x\in X\), partition \(V\).
\end{theorem}

Neither the legal set \(A\) nor the tile \(B\) is required to be measurable.

\begin{theorem}[The two cases]\label{thm:dichotomy}
The following are equivalent.
\begin{enumerate}
\item[(a)] \(V=\{0\}\).
\item[(b)] No graph on \(\R^d\) that has an edge and is invariant under translations and \(K\) attains its finitary fractional chromatic number on a finite set.
\item[(c)] If \(n\ge1\), \(x_1,\dots,x_n\in\R^d\), \(a_1,\dots,a_n\in\C\) and \(\sum_ja_j\ne0\), then the only function \(f\colon\R^d\to\C\) with \(\sum_ja_jf(z+kx_j)=0\) for all \(z\in\R^d\) and \(k\in K\) is \(f=0\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Uniform enlargement]\label{thm:enlarge}
For all integers \(n\ge2\) and \(M\ge0\) there are a computable rational number \(\varepsilon(n,M)>0\) and a computable integer \(N(n,M)\) such that the following holds for every \(d\ge1\) and every closed group \(K\subset\mathrm O(d)\) for which there is a trigonometric polynomial curve in \(K^0\) of degree at most \(M\) with mean \(0\). Every set \(X\) of \(n\) points lies in a finite set \(Y\) with \(|Y|\le N(n,M)\) and \(\alpha_H(Y)/|Y|\le\beta_H(X)-\varepsilon(n,M)\) for all eligible families \(H\) with \(X\notin H\) simultaneously.
\end{theorem}

For \(K=\mathrm{SO}(d)\), \(d\ge2\), take \(M=3\) (Proposition~\ref{prop:so}). For \(n=2\), \(M\ge1\), the least size permitting a positive loss uniformly over all admissible \(d,K\) is the least odd integer above \(M\) (Propositions~\ref{prop:size} and~\ref{prop:lower}). For \(n\ge3\) we know no good bounds.

\begin{proposition}\label{prop:clique}
If \(V\ne\{0\}\), there is a graph on \(\R^d\), invariant under translations and \(K\) and regular of finite positive degree, whose chromatic number and finitary fractional chromatic number both equal the size of a finite clique in it.
\end{proposition}

\begin{proposition}\label{prop:zero}
If \(V=\{0\}\), there is a trigonometric polynomial curve in \(K^0\) with mean \(0\).
\end{proposition}

\emph{Idea of the proof.} The five theorems rest on the theorem of Evertse, Schlickewei and Schmidt \cite{ess}; the two propositions do not. First, the Nullstellensatz reduces the identity to a statement about characters. Second, \cite{ess} and van der Waerden's theorem give an arithmetic progression of angles along which the sums split in the same way. Third, a linear recurrence forces the ratios within each minimal vanishing subsum to be roots of unity. Finally, linear algebra over cyclotomic fields ends the proof.

\section{Finitely many rotations}\label{sec:rot}

We prove Theorem~\ref{thm:rotations}. For \(n=1\) take \(L=D=C=1\), \(\theta_1=0\) and \(B_1=T_{Px_1-R(0)x_1}\). Then \(Q=B_1Q_1\), and both additional statements follow. From now on \(n\ge2\) and \(M\ge1\) are fixed.

\begin{lemma}\label{lem:packet}
Let \(q\ge2\) be an integer and let \(t=e^{i\theta}\) be the root of \(qt^2-t+q=0\) in the upper half plane, so \(\cos\theta=1/(2q)\). For every \(s\ge1\) there is a polynomial \(H_s(Z)=\sum_{h=0}^{2M}\eta_hZ^h\) with integer coefficients such that \(\eta_{2M}\ne0\), \(H_s(1)\equiv(-1)^M\pmod q\), and
\begin{equation}\label{eq:rec}
 \sum_{h=0}^{2M}\eta_h\,y(k+hs)=0\qquad(k\in\Z)
\end{equation}
for all sequences \(y(k)=\sum_{m=1}^M(\cos(mk\theta)\,c_m+\sin(mk\theta)\,s_m)\) with \(c_m,s_m\) in a real vector space.
\end{lemma}

\begin{proof}
The roots of \(qt^2-t+q\) are not real and have product \(1\), so they are \(t\) and \(t^{-1}\) with \(|t|=1\). Put \(t_{r}=q^r(t^r+t^{-r})\) for every integer \(r\ge0\). Then \(t_{0}=2\), and \(t_{1}=1\) by the equation for \(t\). Multiplying \(t^{r-1}+t^{-(r-1)}\) by \(q(t+t^{-1})=1\) gives \(t_{r}=t_{r-1}-q^2t_{r-2}\) for every integer \(r\ge2\). Hence \(t_{r}\) is an integer for every integer \(r\ge0\), and \(t_{r}\equiv1\pmod q\) for every integer \(r\ge1\). Let \(H_s(Z)=\prod_{m=1}^M(q^{ms}Z^2-t_{ms}Z+q^{ms})\). The factor for \(m\) is \(q^{ms}(Z-t^{ms})(Z-t^{-ms})\). The leading coefficient is a power of \(q\), and at \(Z=1\) every factor is \(2q^{ms}-t_{ms}\equiv-1\pmod q\). In the complexified space \(y(k)\) is a combination of the sequences \(t^{mk}\) and \(t^{-mk}\) with \(1\le m\le M\). For \(y(k)=t^{\pm mk}\) the left side of \eqref{eq:rec} is \(t^{\pm mk}H_s(t^{\pm ms})=0\).
\end{proof}

So \(H_s(1)\) is coprime to \(q\), and it is not \(0\) since \(q\ge2\). Put \(r_0=2Mn\),
\(c=n^n\,3^{\,n(6(n-1))^{3(n-1)}(r_0(n-1)+1)}\), and let \(W\) be the van der Waerden number such that every coloring of \(\{1,\dots,W\}\) with at most \(c\) colors has a monochromatic arithmetic progression of length \(2M+1\). It can be found by trying all colorings. Let \(q_1=n!\). Given \(q_r\), let \(\theta^{(r)}\) and \(H^{(r)}_s=\sum_h\eta^{(r,s)}_hZ^h\) be the angle and the polynomials of Lemma~\ref{lem:packet} for \(q=q_r\). Let \(N_r\) be the product of the numbers \(|H_s^{(r)}(1)|\) for \(1\le s\le(W-1)/(2M)\), and let \(q_{r+1}=n!\,N_1\cdots N_r\).
Every \(q_r\) is divisible by \(n!\), and by \(N_h\) for \(h<r\). Since \(N_r\) is coprime to \(q_r\), the numbers \(N_1,\dots,N_n\) are pairwise coprime, and none of them has a prime factor \(\le n\). The angles of Theorem~\ref{thm:rotations} are the \(L=nW\) numbers \(k\theta^{(r)}\) with \(1\le r\le n\) and \(1\le k\le W\). Their sines and cosines are polynomials in \(\cos\theta^{(r)}\) and \(\sin\theta^{(r)}\), so they are algebraic.

Let \(U\) be the abelian group with generators \(e_{rkj}\), where \(1\le r,j\le n\) and \(1\le k\le W\), and relations
\(\sum_{h=0}^{2M}\eta_h^{(r,s)}e_{r,k+hs,j}=0\) for \(k,s\ge1\) with \(k+2Ms\le W\). Let \(U_r\) be the subgroup generated by the \(e_{rkj}\) with this \(r\).

\begin{lemma}\label{lem:U}
The rank of \(U_r\) is at most \(r_0=2Mn\). For \(R\), \(P\) and \(x_1,\dots,x_n\) as in Theorem~\ref{thm:rotations} there is a homomorphism \(\varphi\colon U\to\R^d\) with \(\varphi(e_{rkj})=(R(k\theta^{(r)})-P)x_j\).
\end{lemma}

\begin{proof}
The relations with \(s=1\) and \(\eta_{2M}^{(r,1)}\ne0\) express \(e_{r,k+2M,j}\) in \(U_r\otimes\Q\) by the \(e_{rk'j}\) with \(k\le k'<k+2M\). So the elements with \(k\le2M\) span \(U_r\otimes\Q\). The map \(\varphi\) exists since \(k\mapsto(R(k\theta^{(r)})-P)x_j\) satisfies the relations by Lemma~\ref{lem:packet}.
\end{proof}

We use the theorem of Evertse, Schlickewei and Schmidt \cite[Theorem 1.1]{ess}. \emph{Let \(\Gamma\) be a subgroup of \((\C^\times)^m\) of finite rank \(r\), and let \(b_1,\dots,b_m\in\C^\times\). Then at most \(\exp((6m)^{3m}(r+1))\) elements \(y\in\Gamma\) satisfy \(b_1y_1+\dots+b_my_m=1\) and have no vanishing subsum, that is, \(\sum_{i\in I}b_iy_i\ne0\) for all nonempty \(I\).} The source treats every algebraically closed field of characteristic \(0\).

Let \(J\subset\{1,\dots,n\}\) be nonempty and \(b_j\in\C^\times\) for \(j\in J\). Let \(u\in(\C^\times)^J\) with \(\sum_{j\in J}b_ju_j=0\). Repeatedly split off a nonempty subset with vanishing sum that is minimal under inclusion. This gives a partition \(\mathfrak p\) of \(J\) into blocks such that the sum over each block is \(0\) and no nonempty proper subset of a block has sum \(0\). We call the pair of \(\mathfrak p\) and the ratios \(\xi_j=u_j/u_{\min\mathfrak b}\), for \(j\) in the block \(\mathfrak b\), a \emph{shape} of \(u\).

\begin{lemma}\label{lem:shapes}
Let \(\Gamma\subset\C^\times\) be a group of rank at most \(r_0\) and fix the \(b_j\). The vectors \(u\in\Gamma^J\) with \(\sum_{j\in J}b_ju_j=0\) have at most \(c\) shapes.
\end{lemma}

\begin{proof}
There are at most \(n^n\) partitions. Every block \(\mathfrak b\) has at least two elements. Let \(j_0=\min\mathfrak b\) and \(m=|\mathfrak b|-1\le n-1\). The ratios \(y_j=u_j/u_{j_0}\), \(j\in\mathfrak b\setminus\{j_0\}\), lie in \(\Gamma\) and satisfy \(\sum_j(-b_j/b_{j_0})y_j=1\) without a vanishing subsum. The group \(\Gamma^m\) has rank at most \((n-1)r_0\). So there are at most \(\exp((6(n-1))^{3(n-1)}(r_0(n-1)+1))\) possibilities for these ratios. A partition has at most \(n\) blocks, and \(e<3\).
\end{proof}

Let \(\mu_N\) be the group of \(N\)-th roots of unity in \(\C\).

\begin{lemma}\label{lem:cyc}
Let \(m\) and \(N\) be coprime, and let every prime factor of \(N\) be larger than \(n\). If \(c_1,\dots,c_n\in\Q(\mu_m)\) and \(\xi_1,\dots,\xi_n\in\mu_N\) satisfy \(\sum_jc_j\xi_j=0\), then \(\sum_jc_j=0\).
\end{lemma}

\begin{proof}
We use induction on the number of distinct prime factors of \(N\). The case \(N=1\) is trivial. Let \(N=p^aN'\) with \(p\nmid N'\) and \(a\ge1\). Let \(\zeta\) be a primitive \(p^a\)-th root of unity and write \(\xi_j=\zeta^{e_j}\omega_j\) with \(0\le e_j<p^a\) and \(\omega_j\in\mu_{N'}\). Over \(F'=\Q(\mu_{mN'})\) the number \(\zeta\) has the minimal polynomial \(\Phi(Z)=\sum_{h=0}^{p-1}Z^{hp^{a-1}}\), as \(p\nmid mN'\). It divides \(g(Z)=\sum_jc_j\omega_jZ^{e_j}\), so \(g=\Phi u\) with \(\deg u<p^{a-1}\) or \(u=0\). Therefore the coefficient of \(g\) at \(Z^{e+hp^{a-1}}\), for \(0\le e<p^{a-1}\), is the same for \(h=0,\dots,p-1\). But \(g\) has at most \(n<p\) nonzero coefficients, so these \(p\) equal coefficients are \(0\). Hence \(g=0\), and \(g(1)=\sum_jc_j\omega_j=0\). By induction \(\sum_jc_j=0\).
\end{proof}

\begin{lemma}\label{lem:row}
Let \(v_r\in(\mu_{N_r})^n\) for \(r=1,\dots,n\), with \(N_r\) as above. Then \(\one=(1,\dots,1)\) lies in the complex span of \(v_1,\dots,v_n\).
\end{lemma}

\begin{proof}
Let \(E_r\) be the span of \(v_1,\dots,v_r\). We show that \(\one\notin E_{r-1}\) implies \(v_r\notin E_{r-1}\). Let \(m=N_1\cdots N_{r-1}\) and \(F=\Q(\mu_m)\). The vectors \(\one,v_1,\dots,v_{r-1}\) have entries in \(F\), so some \(c\in F^n\) satisfies \(\sum_jc_jv_{h,j}=0\) for \(h<r\) and \(\sum_jc_j\ne0\). If \(v_r\in E_{r-1}\), then \(\sum_jc_jv_{r,j}=0\), and Lemma~\ref{lem:cyc} with \(N=N_r\) gives \(\sum_jc_j=0\), a contradiction. Now if \(\one\notin E_n\), then \(\dim E_r=r\) for all \(r\le n\), so \(E_n=\C^n\) contains \(\one\), a contradiction.
\end{proof}

\begin{proposition}\label{prop:char}
Let \(\lambda\colon U\to\C^\times\) be a homomorphism and let \(b\in\C^n\) satisfy \(\sum_jb_j\lambda(e_{rkj})=0\) for all \(r\) and \(k\). Then \(\sum_jb_j=0\).
\end{proposition}

\begin{proof}
Let \(J=\{j:b_j\ne0\}\). Assume \(J\ne\emptyset\). Write \(u_{rkj}=\lambda(e_{rkj})\) and fix \(r\). The group \(\lambda(U_r)\) has rank at most \(r_0\). Color each \(k\in\{1,\dots,W\}\) by a shape of the vector \((u_{rkj})_{j\in J}\). By Lemma~\ref{lem:shapes} at most \(c\) colors occur, so there are \(k,s\ge1\) with \(k+2Ms\le W\) such that \(k,k+s,\dots,k+2Ms\) have the same shape \((\mathfrak p,\xi)\). Let \(j\) lie in the block \(\mathfrak b\) and let \(j_0=\min\mathfrak b\). Apply \(\lambda\) to the relations of \(U\) for \(j\) and for \(j_0\) and divide. This gives \(1=\prod_h(u_{r,k+hs,j}/u_{r,k+hs,j_0})^{\eta_h^{(r,s)}}=\xi_j^{H_s^{(r)}(1)}\). Since \(s\le(W-1)/(2M)\), the exponent divides \(N_r\) up to sign, so \(\xi_j\in\mu_{N_r}\). Put \(v_{r,j}=\xi_j\) for \(j\in J\) and \(v_{r,j}=1\) otherwise. The sum of \(b_ju_{rkj}\) over each block is \(0\), so \(\sum_jb_jv_{r,j}=0\). This holds for \(r=1,\dots,n\). So \(\sum_jb_j=0\) by Lemma~\ref{lem:row}.
\end{proof}

Let \(\Q[U][A_1,\dots,A_n]\) be the polynomial ring over the group algebra of \(U\), where \([u]\) is the basis element of \(u\in U\). Put \(\Sigma=A_1+\dots+A_n\) and \(F_{rk}=\sum_jA_j[e_{rkj}]\).

\begin{proposition}\label{prop:identity}
There are \(D\ge1\) and elements \(B_{rk}\in\Q[U][A_1,\dots,A_n]\), homogeneous of degree \(D-1\) in \(A_1,\dots,A_n\), with \(\Sigma^D=\sum_{r,k}B_{rk}F_{rk}\). They can be computed from \(n\) and \(M\).
\end{proposition}

\begin{proof}
The algebra \(\C[U][A_1,\dots,A_n]\) is finitely generated. A homomorphism \(\chi\) from it to \(\C\) consists of a homomorphism \(\lambda\colon U\to\C^\times\) and a vector \(b=(\chi(A_j))_j\in\C^n\). If it annihilates all \(F_{rk}\), then \(\chi(\Sigma)=\sum_jb_j=0\) by Proposition~\ref{prop:char}. By Hilbert's Nullstellensatz a power \(\Sigma^D\) lies in the ideal generated by the \(F_{rk}\) over \(\C\). Apply to the coefficients a \(\Q\)-linear map to \(\Q\), defined on the space spanned by \(1\) and the finitely many coefficients that occur, that sends \(1\) to \(1\). This gives an identity with rational coefficients. Its part of degree \(D\) is the identity claimed. To compute it, bring the relation matrix of \(U\) into Smith normal form, so that equality in \(U\) can be decided, and try all candidates \((D,(B_{rk}))\) one after the other. Since a solution exists, the search ends.
\end{proof}

Fix the solution found by this search and write it as a list of terms, \(B_{rk}=\sum_{\tau\in\mathcal J_{rk}}c_\tau A^{\alpha_\tau}[u_\tau]\) with \(c_\tau\in\Q^\times\), \(|\alpha_\tau|=D-1\) and \(u_\tau\in U\).
Let \(\mathcal J\) be the disjoint union of the sets \(\mathcal J_{rk}\), which is not empty, and let \(C=\max(1,\sum_\tau|c_\tau|)\).

\begin{proof}[Proof of Theorem~\ref{thm:rotations}]
Let \(\varphi\) be the homomorphism of Lemma~\ref{lem:U}. The rule \([u]\mapsto T_{\varphi(u)}\), \(A_j\mapsto a_jT_{Px_j}\) defines a homomorphism of algebras \(\Q[U][A_1,\dots,A_n]\to\cT_d\). It maps \(\Sigma\) to \(Q\) and \(F_{rk}\) to \(\sum_ja_jT_{Px_j}T_{(R(k\theta^{(r)})-P)x_j}\), which is the operator \(Q_i\) for the angle \(k\theta^{(r)}\). So Proposition~\ref{prop:identity} becomes \(Q^D=\sum_iB_iQ_i\), where \(B_i\) is the sum of the operators \(c_\tau a^{\alpha_\tau}T_v\) with \(v=\sum_j\alpha_{\tau,j}Px_j+\varphi(u_\tau)\). They have the form claimed, as \(\varphi(u_\tau)\) is an integer combination of the vectors \(R(\theta_i)x_j-Px_j\). The norm bound follows from \(|a^{\alpha_\tau}|\le(\sum_j|a_j|)^{D-1}\) and the triangle inequality.

If \(P=0\) and \(s=\sum_ja_j\ne0\), then \(Q=s\,\Id\) and \(f=s^{-D}\sum_iB_i(Q_if)\) for all \(f\). Finally let \(\pi\) be a unitary representation. The operator \(\pi(Q)\) is normal, because it commutes with its adjoint \(\sum_j\overline{a_j}\pi(-Px_j)\). If all \(\pi(Q_i)\) annihilate \(\xi\), then \(\pi(Q)^D\xi=0\), and \(\pi(Q)\xi=0\) by normality.
\end{proof}

\emph{Small cases.} For \(n=2\) put \(\varrho_i=T_{(R(\theta_i)-P)(x_1-x_2)}\) and \(G_i=T_{(P-R(\theta_i))x_2}Q_i=a_1T_{Px_1}\varrho_i+a_2T_{Px_2}\). If \(L\) is odd and \(\sum_{i=1}^L(-1)^ie^{im\theta_i}=0\) for \(1\le m\le M\), then \(\varrho_1\varrho_2^{-1}\varrho_3\cdots\varrho_L=1\). So \(Q=G_1-\nobreak{\sum_l\varrho_1\varrho_2^{-1}\cdots\varrho_{2l-1}\varrho_{2l}^{-1}(G_{2l}-G_{2l+1})}\) with \(1\le l\le(L-1)/2\), and \(D=1\), \(C=L\). For \(M=1\) take the angles \(0,\frac\pi3,\frac{2\pi}3\), and for \(M=2\) take \(0,\frac\pi6,\frac\pi2,\frac{5\pi}6,\pi\).

Equally spaced angles need not suffice. Let \(\omega=e^{2\pi i/3}\), \(\zeta=e^{i\pi/3}\) and \(h(p+q\zeta)=\omega^{p+2q}\) for \(p,q\in\Z\), and \(h=0\) elsewhere on \(\C=\R^2\). Then \(h(z\pm\kappa)=\omega^{\pm1}h(z)\) if \(\kappa^3=1\). So the angles \(2\pi k/3\) fail for the points \(1,0\) with weights \(1,-\omega\), and the angles \(\pi k/3\) fail for \(0,1,-1\) with weights \(1\).

For \(n=3\), \(M=1\) every finite list of angles needs \(D\ge2\). For the rotation \(R(\theta)\) of \(\R^3=\R^2\times\R\) about the third axis take the points \((u,0),(-u,0),(0,1)\) with \(|u|=1\), weights \(1,1,-2\) and \(f(w,h)=|w|^2+h\). Then all \(Q_if=0\), but \(Qf=-2\).

\section{A curve whose mean is the projection}\label{sec:curve}

For a closed connected group \(G\subset\mathrm O(d)\) let \(P_G=\int_Gg\,dg\) with the normalized Haar measure. By invariance \(P_G\) is the orthogonal projection onto \(\Fix(G)\). A \emph{circle} in \(G\) is a continuous homomorphism \(\gamma\colon\R/2\pi\Z\to G\), possibly trivial, and its average is the mean of \(\gamma\).

\begin{proposition}\label{prop:product}
For every closed connected subgroup \(G\subset\mathrm O(d)\), \(P_G\) is a finite product of elements and averages of circles of \(G\).
\end{proposition}

\begin{proof}
Induct on \(\dim G\), with \(P_G=\Id\) in dimension zero. For a torus \(G=\mathfrak g/\Lambda\), \(\exp X\) acts on joint eigenspaces in \(\C^d\) by \(e^{2\pi i\nu(X)}\) for finitely many linear forms integral on \(\Lambda\). Choose \(p\in\Lambda\) outside the kernels of the nonzero weights. Averaging \(\exp(\theta p/2\pi)\) retains exactly the zero weight.

For nonabelian \(G\) choose a maximal torus \(T\) and lift an element of order two in the positive-dimensional torus \(T/(T\cap Z(G))\) to \(s\in T\). The involution \(\sigma(g)=sgs^{-1}\) has fixed subgroup with identity component \(G_s\supseteq T\) of smaller dimension. In a bi-invariant metric the eigenspaces of \(\mathrm{Ad}(s)\) split \(\mathfrak g\) orthogonally into \(\mathrm{Lie}(G_s)\) and the negative eigenspace \(\mathfrak p\). A shortest geodesic from \(G_s\) to \(g\) starts normally, hence \(g=h\exp X\) for \(h\in G_s,X\in\mathfrak p\). Thus \(\sigma(g)^{-1}=\exp(X)h^{-1}=h^{-1}gh^{-1}\). Since \(s\in G_s\), this gives \(g^{-1}\in G_s\,g\,G_s\).

\emph{For every continuous irreducible unitary representation \(\varrho\) of \(G\) on a finite-dimensional complex space \(E\), the fixed space \(E^{G_s}\) has dimension at most \(1\).} Let \(\Pi\) be the orthogonal projection onto \(E^{G_s}\) and \(A(g)=\Pi\varrho(g)\Pi\). This operator depends only on \(G_s\,g\,G_s\), so \(A(g)^*=A(g^{-1})=A(g)\). Also \(A(g_1)A(g_2)=\int_{G_s}A(g_1hg_2)\,dh\) is self-adjoint, so the operators \(A(g)\) commute. By Burnside's theorem the \(\varrho(g)\) span all endomorphisms of \(E\), so the restrictions of the \(A(g)\) to \(E^{G_s}\) span all endomorphisms of \(E^{G_s}\). These commute only if \(\dim E^{G_s}\le1\).

\emph{If \(\varrho\) is also nontrivial and \(\dim E^{G_s}=1\), then \(\Pi\varrho(g)\Pi=0\) for some \(g\in G\).} Let \(v\) be a unit vector in \(E^{G_s}\). The function \(\phi(g)=\langle\varrho(g)v,v\rangle\) is real, since \(A(g)\) is self-adjoint. It is continuous with \(\phi(1)=1\), and its integral over \(G\) is \(0\). So it has a zero \(g\) on the connected group \(G\), and \(\Pi\varrho(g)\Pi=\phi(g)\Pi=0\).

Among irreducible summands of \(\C^d\) list the nontrivial ones \(E_i\) with a \(G_s\)-fixed line. Choose \(g_i\) as above for each. Then \(P_G=P_{G_s}g_1P_{G_s}\cdots g_eP_{G_s}\), where \(e\) is their number. Both sides preserve trivial summands and kill summands without fixed vectors for \(G_s\). On \(E_i\) the compressions are scalar on the fixed line and the \(i\)th vanishes. Induction applies to \(P_{G_s}\). The product for \(P_G\) has the form of a construction of designs on compact groups \cite[Corollary 7.1]{bnoz}. The choice of \(G_s\), the reduction to circles and the passage to one curve below are not taken from there.
\end{proof}

\begin{corollary}\label{cor:curve}
For every closed connected subgroup \(G\subset\mathrm O(d)\) there is a trigonometric polynomial curve in \(G\) with mean \(P_G\).
\end{corollary}

\begin{proof}
Write \(P_G=g_0\bar\gamma_1g_1\cdots\bar\gamma_mg_m\) with \(m\ge1\), \(g_i\in G\) and averages \(\bar\gamma_i\) of circles \(\gamma_i\) in \(G\). Entries of a circle in \(\mathrm O(d)\) are trigonometric polynomials. So \(\Psi(\theta_1,\dots,\theta_m)=g_0\gamma_1(\theta_1)g_1\cdots\gamma_m(\theta_m)g_m\) is a finite sum \(\sum_\nu\psi_\nu e^{i\nu\cdot\theta}\) over \(\nu\in\Z^m\), and \(\psi_0=P_G\). Choose an integer \(b>1\) exceeding every \(|\nu_l|\) that occurs and put \(R(\theta)=\Psi(\theta,b\theta,\dots,b^{m-1}\theta)\in G\). The term of \(\nu\) has the frequency \(\sum_l\nu_lb^{l-1}\). If it is \(0\), then \(b\mid\nu_1\), so \(\nu_1=0\), and by induction \(\nu=0\). So \(R\) has mean \(P_G\).
\end{proof}

For \(G=\mathrm{SO}(3)\) and \(s=\operatorname{diag}(-1,-1,1)\), \(G_s\) consists of rotations \(\gamma(\theta)\) about the third axis. Their average \(P_{G_s}\) projects onto that axis. A quarter-turn \(g\) about the first axis sends it to a perpendicular line, so \(P_{G_s}gP_{G_s}=0=P_G\). Taking \(b=2\) gives the degree-three curve \(\gamma(\theta)g\gamma(2\theta)\).

For \(G=K^0\) the mean is \(P\). If \(V=\{0\}\), then \(P=0\), which proves Proposition~\ref{prop:zero}. Conversely, if any such curve \(R\) in \(K^0\) has mean \(0\), then averaging \(R(\theta)v=v\) gives \(v=0\) for all \(v\in V\), so \(V=\{0\}\). The group \(K^0\) is normal in \(K\). So \(kgv=g(g^{-1}kg)v=gv\) for \(v\in V\), \(g\in K\) and \(k\in K^0\). Hence \(gV=V\), so the maps \(g|_V\) form a group, and \(gP=Pg\) as \(g\) is orthogonal. Since \(K^0\) has finite index in \(K\) and acts trivially on \(V\), we have proved the following.

\begin{lemma}\label{lem:V}
The set of the maps \(g|_V\), \(g\in K\), is finite.
\end{lemma}

\section{Attainment}\label{sec:attain}

We prove Theorem~\ref{thm:attain}. Write \(\beta=\beta_H(X)\). Since \(H\) contains the singletons, \(0<\beta\le1\), and \(\chi_{f,H}(X)=\chi_{f,H}(\R^d)\) means that \(\beta_H(S)\ge\beta\) for all finite nonempty \(S\).

Given a legal \(A\) satisfying \eqref{eq:sat}, average \eqref{eq:sat} at \(g=\Id\) against any probability weight \(w\) on \(S\). Then \(\sum_j a_j w(S\cap(A-Px_j))=\beta\). Some intersection has weight at least \(\beta\) and belongs to \(H\) by translation invariance. Thus \(\beta_H(S)\ge\beta\).

\emph{Step 1: an invariant law.} Conversely assume attainment. Legal indicators form a closed, hence compact subspace \(\Omega\subset\{0,1\}^{\R^d}\) with commuting homeomorphisms \((\tau_v\omega)(z)=\omega(z+v)\). For finite nonempty \(S\) let \(\mathcal M_S\) consist of regular Borel probability laws on \(\Omega\) with \(\Pr(\omega(z)=1)\ge\beta\) for \(z\in S\). This convex weak-\(*\) compact set is nonempty by finite minimax since \(\beta_H(S)\ge\beta\). Taking unions of the \(S\)'s gives the finite intersection property. The common intersection is shift invariant, so Markov--Kakutani gives an invariant law \(\mu\) there, with \(m=\mu(\omega(z)=1)\ge\beta\) independent of \(z\).

\emph{Step 2: saturation along \(K\).} Let \(a'\) be an optimal weight on \(X\), let \(k\in K\) and \(z\in\R^d\). For every \(\omega\in\Omega\) the set of the \(x_j\) with \(\omega(z+kx_j)=1\) is in \(H\) by invariance. So
\begin{equation}\label{eq:opt}
 \sum_{j=1}^na'_j\,\omega(z+kx_j)\le\beta .
\end{equation}
The integral of the left side is \(m\). Hence \(m=\beta\), and equality holds in \eqref{eq:opt} for \(\mu\)-almost every \(\omega\).

\emph{Step 3: projection.} The formula \(\pi(v)[f]=[f\circ\tau_v]\) defines a unitary representation of \(\R^d\) on \(L^2(\Omega,\mu)\). Let \(f_0(\omega)=\omega(0)-\beta\), so \(\pi(v)[f_0]\) is the class of \(\omega\mapsto\omega(v)-\beta\). Let \(R\) be a curve in \(K^0\) with mean \(P\), let \(M\ge1\) be a bound for its degree, and let \(g\in K\). Apply Theorem~\ref{thm:rotations} to the curve \(gR\), whose mean is \(gP\), the points \(x_j\) and the coefficients \(a'_j\). The class \(\pi(Q_i)[f_0]\) is that of \(\omega\mapsto\sum_ja'_j\omega(gR(\theta_i)x_j)-\beta\), which is \(0\) by Step~2 with \(k=gR(\theta_i)\in K\) and \(z=0\). So \(\pi(Q)[f_0]=0\), and after applying \(\pi(z)\) the continuous function \(\omega\mapsto\sum_ja'_j\,\omega(z+gPx_j)-\beta\) vanishes \(\mu\)-almost everywhere, for every optimal \(a'\), every \(g\in K\) and every \(z\in\R^d\).

\emph{Step 4: one set.} A continuous function that vanishes almost everywhere vanishes on the whole support of \(\mu\), which is nonempty since \(\mu\) is regular. For any \(\omega\) in it, the set \(A=\{y:\omega(y)=1\}\) is \(H\)-legal and satisfies \eqref{eq:sat} for every optimal \(a\).\qed

\section{One forbidden configuration}\label{sec:tiling}

In Theorem~\ref{thm:tiling}, \(H=H_X\) is eligible since \(K\) is a group and \(n\ge2\). Exactly the proper subsets of \(X\) are legal among its subsets. Their maximum weight \(1-\min_x w(x)\) has minimum \(\beta_H(X)=(n-1)/n\) only at uniform \(w\). Thus Theorem~\ref{thm:attain} gives attainment exactly when some legal \(A\) has
\(b=1-\one_A\) satisfying
\begin{equation}\label{eq:tile}
 \sum_{j=1}^nb(z+gPx_j)=1\qquad\text{for all }z\in\R^d,\ g\in K.
\end{equation}

Coincident projections would give \(2b(z+Px_i)\le1\) for every \(z\) at \(g=\Id\), forcing \(b=0\). Thus \(P\) is injective on \(X\), and restricting \eqref{eq:tile} to \(V\) gives the required partition with \(B=\{v\in V:b(v)=1\}\). Conversely given injectivity and the partition, take \(A=\{y:Py\notin B\}\). Since \(P(z+gx)=Pz+gPx=P(z+gPx)\) belongs to \(B\) for exactly one \(x\in X\), \(A\) misses one point of every copy and satisfies \eqref{eq:tile}.\qed

\begin{example}\label{ex:heights}
For rotations about the vertical axis in \(\R^3\), \(V\) is that axis, fixed pointwise. For two heights at distance \(h>0\) take \(B=2h\Z+[0,h)\). Translate three distinct heights to \(0,a,b\) and put \(\Lambda=\Z a+\Z b\). \emph{A tile exists if and only if a homomorphism \(\psi\colon\Lambda\to\Z/3\Z\) maps \(a\) and \(b\) to the two nonzero elements.} Indeed, in each coset of \(\Lambda\) take a translate of \(\ker\psi\). Conversely a tile induces on each coset a tiling of \(\Lambda\cong\Z\) or \(\Z^2\) by translates of the generating set \(\{0,-a,-b\}\). For such tilings Horak and Kim showed that \(\psi\) exists \cite[Theorems 18 and 19]{hk} and that the tiling is invariant under \(3\Lambda\) \cite[Theorem 16]{hk}. They credit the invariance to Szegedy.

Here is the argument for three heights. For the tile indicator \(f\) put \(S=1+T_a+T_b\). Then \(Sf=1\), so \(0\equiv 3^2=S^3f\equiv f+T_{3a}f+T_{3b}f\pmod3\). The three indicators agree, giving both periods. On each coset \(f\) descends to \(\Lambda/3\Lambda\) with mean \(1/3\). Being nonconstant, it has a nonzero Fourier coefficient at some nontrivial character \(\chi\). Thus \(Sf=1\) forces \(1+\chi(a)+\chi(b)=0\), so the two values are the distinct primitive cube roots, giving \(\psi\).

If \(b/a\) is irrational, then \(\Lambda\) is free on \(a\) and \(b\), so \(\psi\) exists. Then \(3\Lambda\) is dense. A measurable tile indicator would be invariant almost everywhere under each shift by continuity of translations in \(L^1_{\rm loc}\). Its interval averages would depend only on length, so differentiation would make it constant almost everywhere, impossible for three translates partitioning the line. If \(b/a\) is rational, scale to coprime integers \(a,b\). Then \(\Lambda=\Z\), and the criterion says that \(0,a,b\) are distinct modulo \(3\). Points at the heights \(0,1,3\) on one vertical line have a finite certificate: a subset of \(\{0,\dots,10\}\) without a translate of \(\{0,1,3\}\) has at most \(\val{window_small}\) elements, and \(\val{window_small_ratio}<2/3\). For sets that tile also with the mirror image, this criterion and the remark on measurability are due to Gao, Miller and Weiss \cite[Propositions 2.1 and 2.2]{gmw}.
\end{example}

\section{The two cases}\label{sec:dich}

\emph{From (a) to (c).} Let \(R\) be the curve of Proposition~\ref{prop:zero}. If \(f\) satisfies the equations in (c), then \(Q_if=0\) for all \(i\), and \(f=0\) by the first additional statement of Theorem~\ref{thm:rotations}.

\emph{Enlarging a finite set.} A constant curve in \(\mathrm O(d)\) does not have mean \(0\). So for \(M=0\) no group occurs, and we put \(\varepsilon=N=1\). Let \(M\ge1\) and \(n\ge2\), and let \(R\) be a curve in \(K^0\) of degree at most \(M\) with mean \(0\). With \(C\) and \(\mathcal J\) from Section~\ref{sec:rot} define the computable numbers \(\delta=1/(nC)\), \(\varepsilon(n,M)=\delta/2\) and \(N(n,M)=(2T+1)^{n(|\mathcal J|+1)}\), where \(T\ge1\) is the least integer with \((1-\delta/2)^{-T}>(2T+1)^{n(|\mathcal J|+1)}\).

\begin{proof}[Proof of Theorem~\ref{thm:enlarge}]
After a translation \(0\in X\). For \(\tau\in\mathcal J\) let \(\theta_\tau\) be the angle of the operator to which \(\tau\) belongs, let \(v_\tau=\varphi(u_\tau)\), and put \(s_{\tau j}=v_\tau+R(\theta_\tau)x_j\). Let \(S_0\) consist of \(X\) and all \(s_{\tau j}\), so \(|S_0|\le n(|\mathcal J|+1)\). Let \(D_t\) be the set of all sums of at most \(t\) elements of \(S_0\cup(-S_0)\). Since \(0\in S_0\), these sets increase with \(t\), they contain \(X\) for \(t\ge1\), and \(|D_t|\le(2t+1)^{n(|\mathcal J|+1)}\). If \(|D_{t-1}|<(1-\delta/2)|D_t|\) held for all \(t=1,\dots,T\), then \(|D_T|>(1-\delta/2)^{-T}\), against the choice of \(T\). So we can fix \(t\le T\) with \(|D_t\setminus D_{t-1}|\le\frac\delta2|D_t|\). Let \(Y=D_t\).

Let \(H\) be eligible with \(X\notin H\), let \(a\) be an optimal weight on \(X\) and \(\beta=\beta_H(X)\). Then \(\beta\ge\max_ja_j\ge1/n\), and the constant weight shows \(\beta\le1-1/n\). Let \(I\subset Y\) with \(I\in H\) and put \(f=\one_I-\beta\). Then \(|f(z)|\ge1/n\) for all \(z\in\R^d\). Since \(P=0\) and \(\sum_ja_j=1\), we have \(Q=\Id\), and Theorem~\ref{thm:rotations} gives \(f(z)=-\sum_\tau c_\tau a^{\alpha_\tau}\Delta_\tau(z)\) with \(\Delta_\tau(z)=\beta-\sum_ja_j\one_I(z+s_{\tau j})\).
Here \(\Delta_\tau(z)\ge0\), by the argument for \eqref{eq:opt}. Put \(w_\tau=|c_\tau|/\sum_\sigma|c_\sigma|\). Since \(0\le a^{\alpha_\tau}\le1\) and \(\sum_\sigma|c_\sigma|\le C\), it follows that \(\frac1n\le C\sum_\tau w_\tau\Delta_\tau(z)\), that is, \(\sum_{\tau,j}w_\tau a_j\one_I(z+s_{\tau j})\le\beta-\delta\) for all \(z\in\R^d\). Sum this over \(z\in D_t\). For \(y\in I\cap D_{t-1}\) and each pair \((\tau,j)\) the point \(z=y-s_{\tau j}\) lies in \(D_t\) and contributes \(w_\tau a_j\) to the left side. Different \((y,\tau,j)\) give different terms, and for fixed \(y\) the contributions add up to \(1\). So \(|I\cap D_{t-1}|\le(\beta-\delta)|D_t|\), and \(|I|\le(\beta-\delta)|D_t|+|D_t\setminus D_{t-1}|\le(\beta-\delta/2)|Y|\).
\end{proof}

\begin{proposition}[Enlarging two points]\label{prop:size}
Let \(M\ge0\), let \(q>M\) be an odd integer and let \(K\subset\mathrm O(d)\) be a group, closed or not, for which there is a trigonometric polynomial curve in \(K^0\) of degree at most \(M\) with mean \(0\). Here \(K^0\) and eligible families are defined as for closed \(K\). Every set \(X\) of two points lies in a finite set \(Y\) with \(|Y|\le q\) and \(\alpha_H(Y)/|Y|\le\beta_H(X)-1/(2q)\) for all eligible families \(H\) with \(X\notin H\) simultaneously.
\end{proposition}

\begin{proof}
Let \(X=\{x,x+u\}\), let \(R\) be such a curve, and join \(y\) and \(y'\) if \(y-y'=\pm ku\) for some \(k\in K\). The \(q\) vectors \(R(2\pi j/q)u\) have sum \(0\), as the frequencies \(1,\dots,M\) are less than \(q\). They are the steps of a closed walk of odd length \(q\), which contains a cycle of odd length \(\ell\le q\). A translation and an element of \(K\) move an edge of the cycle to \(X\). Let \(Y\) be the set of its vertices. If \(X\notin H\), no member of \(H\) contains an edge. So \(\beta_H(X)=1/2\) and \(\alpha_H(Y)/|Y|\le(\ell-1)/(2\ell)\le1/2-1/(2q)\).
\end{proof}

\begin{proposition}[No smaller size]\label{prop:lower}
Let \(M\ge1\) and let \(q\) be the least odd integer greater than \(M\). There are a closed group \(K\subset\mathrm O(2M)\) with a trigonometric polynomial curve in \(K^0\) of degree at most \(M\) and mean \(0\), a set \(X\) of two points and an eligible family \(H\) with \(X\notin H\) and \(\beta_H(X)=1/2\), such that \(\alpha_H(Y)/|Y|\ge\beta_H(X)\) for every finite set \(Y\supset X\) with fewer than \(q\) points.
\end{proposition}

\begin{proof}
Let \(K\) consist of the matrices \(\operatorname{diag}(e^{i\theta},\dots,e^{Mi\theta})\) on \(\C^M=\R^{2M}\). It is closed, connected and a curve of degree \(M\) with mean \(0\). Let \(u=(1,\dots,1)\) and \(X=\{0,u\}\), and take the graph of the previous proof. A closed walk of length \(\ell\le M\) gives \(\ell\) signs \(\epsilon_i\) and numbers \(z_i\) with \(|z_i|=1\) and \(\sum_i\epsilon_iz_i^m=0\) for \(1\le m\le M\). By the Vandermonde determinant the signs at each value of \(z_i\) add up to \(0\), so \(\ell\) is even. The odd numbers below \(q\) are at most \(M\), so every nonempty set \(Y\) of fewer than \(q\) points induces a bipartite graph. With \(H\) the finite independent sets, \(\alpha_H(Y)\ge|Y|/2\), but \(\beta_H(X)=1/2\).
\end{proof}

Thus for \(M\ge1\) the least \(N(2,M)\) permitting some positive uniform loss is \(q\). It works for \(\varepsilon(2,M)=1/(2q)\). No smaller size works for any positive loss.

\emph{From (a) to (b).} Let \(H\) be the family of finite independent sets of an invariant graph with an edge. Then \(\chi_{f,H}(\R^d)\ge2\), and \(\chi_{f,H}(S)=1\) for nonempty \(S\in H\). If a finite set \(S\) is not in \(H\), then Theorem~\ref{thm:enlarge} gives \(Y\supset S\) with \(\beta_H(Y)\le\alpha_H(Y)/|Y|<\beta_H(S)\). So \(S\) does not attain \(\chi_{f,H}(\R^d)\).

\emph{Fixed vectors give attainment.} Take \(0\ne v\in V\) and let \(F\) be the finite group of restrictions to \(V\) (Lemma~\ref{lem:V}). Then \(\Lambda=\sum_{g\in F}\Z gv\cong\Z^r\) for \(r\ge1\), being finitely generated and torsion-free. Choose representatives \(X\) of \(\Lambda/2\Lambda\). Since \(F\) preserves both groups, \(\Delta=\bigcup_{g\in F}g((X-X)\setminus\{0\})\) is finite, symmetric, \(K\)-invariant and disjoint from \(2\Lambda\). Joining points with difference in \(\Delta\) gives an invariant graph of degree \(|\Delta|\) with clique \(X\). Color each coset \(y_0+\Lambda\) by \(y\mapsto(y-y_0)\bmod 2\Lambda\). Neighbors have different colors, so both numbers in Proposition~\ref{prop:clique} equal \(|X|=2^r\), disproving (b). Each clique \(z+kX\) meets any color class \(A\) exactly once. Thus \(f=\one_A-2^{-r}\ne0\) has \(\sum_{x\in X}f(z+kx)=0\), disproving (c).

\begin{proposition}\label{prop:so}
For every \(d\ge2\) there is a trigonometric polynomial curve in \(\mathrm{SO}(d)\) of degree at most \(3\) with mean \(0\).
\end{proposition}

\begin{proof}
Let \(\rho(\theta)\) be the rotation of the plane by \(\theta\). For even \(d\) take \(d/2\) diagonal blocks \(\rho(\theta)\), which gives degree \(1\) and mean \(0\). For odd \(d\) let \(R(\theta)=R_2(2\theta)R_1(\theta)\), where \(R_1(\theta)\) has \((d-1)/2\) blocks \(\rho(\theta)\) followed by the entry \(1\), and \(R_2(2\theta)\) is \(\rho(2\theta)\) on the last two coordinates and the identity on the others. Up to sign every entry of \(R\) is \(0\), a sine or cosine of \(\theta\) or \(2\theta\), or a product of one of each, which has only the frequencies \(1\) and \(3\). So \(R\) has mean \(0\). For \(d=3\) this curve comes from a path \(U(\theta)\) in \(\mathrm{SU}(2)\) of Yang, Leng and Li \cite[(7)]{yll}: \(R(\theta)\) is the action of \(U(-\theta)^{-1}\) by conjugation on the Hermitian matrices of trace \(0\). Only this case is taken from there.
\end{proof}

The degrees \(1\) for even and \(3\) for odd \(d\) are least. For even \(d\) this is clear. Let \(d\) be odd and let \(R\) have degree at most \(2\) and mean \(0\). Then \(R(0)+R(2\pi/3)+R(4\pi/3)=0\), since the terms of frequency \(1\) and \(2\) cancel. So \(U=R(0)^{-1}R(2\pi/3)\) and \(\Id+U\) are orthogonal. Hence \(U+U^{\mathsf T}=-\Id\) and \(U^2+U+\Id=0\). But \(U\) has a real eigenvalue \(\lambda\), and \(\lambda^2+\lambda+1>0\).

We used \cite{ess} only in Lemma~\ref{lem:shapes}. This proves the following.

\begin{corollary}\label{cor:all}
The theorem of Evertse, Schlickewei and Schmidt implies Theorems \ref{thm:rotations} to \ref{thm:enlarge} and Propositions \ref{prop:clique}, \ref{prop:zero} and \ref{prop:so}.
\end{corollary}

\section{Prior work}\label{sec:prior}

The discrete form of a problem of Pompeiu asks whether a function must vanish if its sums over all copies of a finite set vanish. Zeilberger \cite{zeil} studied it for translates in \(\Z^n\), and Kiss, Laczkovich and Vincze \cite{klv} for congruent copies in the plane. Kiss and Laczkovich \cite[Theorem 1.4]{kl} proved it with weights of nonzero sum for all orientation-preserving isometries of \(\R^d\), \(d\ge2\), which is the implication from (a) to (c) for \(K=\mathrm{SO}(d)\). Like us they use \cite{ess}, but for all algebraic rotations of the plane, and then induction on \(d\). By \cite[Corollary 1.7]{kl}, for given points and weights of nonzero sum the equations inside some finite set force a given value to be \(0\).

For \(K=\mathrm{SO}(d)\), \(d\ge2\), Steps 1, 2 and 4 of Section~\ref{sec:attain} and \cite[Theorem 1.4]{kl}, applied to \(f=\one_A-\beta_H(X)\), already show (b) of Theorem~\ref{thm:dichotomy}. As far as we know, the cited works lack the finite list of angles for all dimensions, curves and points, the case \(P\ne0\), Theorems \ref{thm:attain} and \ref{thm:tiling} for all closed \(K\), and Theorem~\ref{thm:enlarge}.

Matolcsi, Ruzsa, Varga and Zs\'amboki \cite{mrvz} showed that the finitary fractional chromatic number of the unit-distance graph of the plane is at least \(4\). By D\'ucz and Varga \cite{dv} some finite subgraph has independence ratio below \(1/4\), so this number exceeds \(4\). Castro-Silva \cite{cs} studies the density of measurable sets that avoid given configurations.

\section{Data availability and use of AI}\label{sec:data}

The accompanying files contain the formal statements and proofs in Lean and a script for finite checks. The Lean files prove Theorems \ref{thm:rotations} to \ref{thm:enlarge} under the theorem of \cite{ess}, which enters as a hypothesis and is not itself proved there. The hypothesis is Theorem 1.1 of \cite{ess} as quoted in Section~\ref{sec:rot}, with the equation \(b_1y_1+\dots+b_my_m=1\), solutions without a vanishing subsum and the same bound. It is stated, as in the source, for every algebraically closed field of characteristic \(0\). Propositions \ref{prop:clique}, \ref{prop:zero}, \ref{prop:size}, \ref{prop:lower} and \ref{prop:so} and Lemma~\ref{lem:V} are proved there without it. For Lemma~\ref{lem:V} this is the finiteness of the set of maps. That the maps form a group is shown only in the text before the lemma. The other lemmas and propositions, the remarks after the proof of Theorem~\ref{thm:rotations}, the converse of Proposition~\ref{prop:zero}, the least degrees after Proposition~\ref{prop:so} and Example~\ref{ex:heights} have no formal statement that was compared with the text. Further modules, also not compared, prove the two identities for \(n=2\), the failure of both equally spaced lists and that the heights \(0,1,3\) admit no tile.

The Lean package classifies fifteen claims as main in \texttt{fidelity.json}. This paper counts ten main results, the five theorems proved in Lean subject to \cite[Theorem 1.1]{ess} and the five propositions proved without it. The twelve compared theorems of the library also cover Lemma~\ref{lem:V} in the sense above and Corollary~\ref{cor:all}. The latter, \texttt{finite\_\allowbreak{}rotation\_\allowbreak{}projection\_\allowbreak{}and\_\allowbreak{}attainment}, joins the formal statements of its parts under the same hypothesis. AI systems audited the statements.

A program counted declarations in the kernel replay output. The illustrated summary lists \(843\) public theorems and proof instances separately from \(52\) generated lemmas. The latter count combines equation and simplification lemmas with internal and constructor auxiliaries. The comparison of the twelve theorem statements does not check these counts or the witnesses. In this paper's public repository, \texttt{axioms.out} lists the axioms for each declaration queried and \texttt{receipt.json} records the witnesses showing that certain hypotheses can be met. No proof here depends on the counts.

The script works in exact arithmetic. It checks Lemma~\ref{lem:packet} for \(q\in\{2,3,6\}\) and \(M,s\le3\), the curve of Proposition~\ref{prop:so} for \(d=3\), and the criterion of Example~\ref{ex:heights} for coprime \(1\le a<b\le8\) against a search for tiles with a period of at most \(12\). For the certificate of that example it runs through all subsets of \(\{0,\dots,10\}\). It also runs through all subsets of \(\{0,\dots,13\}\), where the largest size is \(\val{window_large}\) and \(\val{window_large_ratio}<2/3\). It does not test Theorem~\ref{thm:rotations}, and it computes none of the numbers \(L\), \(D\), \(C\), \(\varepsilon(n,M)\) and \(N(n,M)\). Apart from the certificate, no proof in the paper depends on the script.

Of \cite{ess} we read the introduction and Theorem 1.1. We did not check its proof. The other works were read in full text or in part, except \cite{su}, of which only a review was read, and \cite{zeil}, of which only the bibliographic record was seen. What we say about \cite{zeil} is taken from the introduction of \cite{kl}.

AI systems assisted in developing and checking the mathematics and in preparing this paper. No human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation} ($849$ declarations axiom-checked in the sealed snapshot, plus $52$ generated lemmas; $879$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $10$ ($50\%$) proved in pure-kernel Lean~4; $5$ more proved in Lean given Evertse, Schlickewei and Schmidt (2002), Theorem~1.1.
\item \textbf{Abstract claims:} $1$ of $6$ ($17\%$) proved in pure-kernel Lean~4; $5$ more proved in Lean given Evertse, Schlickewei and Schmidt (2002), Theorem~1.1.
\item \textbf{All tracked proved claims:} $6$ of $21$ ($29\%$) separately compared in pure-kernel Lean~4; $6$ more proved in Lean given Evertse, Schlickewei and Schmidt (2002), Theorem~1.1; $9$ written outside the comparison (the Lean files may also prove some of these).
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 12/12 exact (automated check only). Witnesses (FiniteRotationProjectionPrincipleTranslation/axioms.out): 6 of 6 binder-inhabitation checks and 3 domain examples checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($52$ definitions ($33$ core + $19$ supporting), $12$ theorem signatures), $6$ of $6$ binder-inhabitation checks and $3$ domain examples checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/finite-rotations-and-fractional-chromatic-attainment}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:rotations}: Finitely many rotations determine the mean & Lean (conditional) & \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation.\allowbreak{}rotation\_\allowbreak{}power\_\allowbreak{}identity} (proved in Lean given Evertse, Schlickewei and Schmidt (2002), Theorem~1.1) \\
Theorem~\ref{thm:attain}: Attainment & Lean (conditional) & \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation.\allowbreak{}attainment\_\allowbreak{}iff\_\allowbreak{}saturation} (proved in Lean given Evertse, Schlickewei and Schmidt (2002), Theorem~1.1) \\
Theorem~\ref{thm:tiling}: One forbidden configuration & Lean (conditional) & \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation.\allowbreak{}forbidden\_\allowbreak{}copy\_\allowbreak{}attainment\_\allowbreak{}iff\_\allowbreak{}tiling} (proved in Lean given Evertse, Schlickewei and Schmidt (2002), Theorem~1.1) \\
Theorem~\ref{thm:dichotomy}: The two cases & Lean (conditional) & \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation.\allowbreak{}fixed\_\allowbreak{}space\_\allowbreak{}trivial\_\allowbreak{}iff} (proved in Lean given Evertse, Schlickewei and Schmidt (2002), Theorem~1.1) \\
Theorem~\ref{thm:enlarge}: Uniform enlargement & Lean (conditional) & \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation.\allowbreak{}uniform\_\allowbreak{}enlargement} (proved in Lean given Evertse, Schlickewei and Schmidt (2002), Theorem~1.1) \\
Proposition~\ref{prop:clique}: A graph that attains its value & Lean Kernel & \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation.\allowbreak{}fixed\_\allowbreak{}space\_\allowbreak{}ne\_\allowbreak{}bot\_\allowbreak{}clique\_\allowbreak{}graph} \\
Proposition~\ref{prop:zero}: A curve with mean 0 & Lean Kernel & \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation.\allowbreak{}fixed\_\allowbreak{}space\_\allowbreak{}bot\_\allowbreak{}curve} \\
Lemma~\ref{lem:packet}: Angles with a recurrence & Written & Step of the written proof \\
Lemma~\ref{lem:U}: The universal group & Written & Step of the written proof \\
Lemma~\ref{lem:shapes}: Few shapes & Written & Step of the written proof \\
Lemma~\ref{lem:cyc}: Roots of unity of coprime order & Written & Step of the written proof \\
Lemma~\ref{lem:row}: The all-ones row & Written & Step of the written proof \\
Proposition~\ref{prop:char}: Characters of the universal group & Written & Step of the written proof \\
Proposition~\ref{prop:identity}: The universal identity & Written & Step of the written proof \\
Proposition~\ref{prop:product}: A product formula for the projection & Written & Step of the written proof \\
Corollary~\ref{cor:curve}: A curve with the projection as mean & Written & Step of the written proof \\
Lemma~\ref{lem:V}: Finitely many maps on V & Lean Kernel & \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation.\allowbreak{}finite\_\allowbreak{}action\_\allowbreak{}on\_\allowbreak{}fixed\_\allowbreak{}space} \\
Proposition~\ref{prop:size}: Enlarging two points & Lean Kernel & \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation.\allowbreak{}two\_\allowbreak{}point\_\allowbreak{}upper} \\
Proposition~\ref{prop:lower}: No smaller size & Lean Kernel & \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation.\allowbreak{}two\_\allowbreak{}point\_\allowbreak{}lower} \\
Proposition~\ref{prop:so}: Degree 3 for all rotations & Lean Kernel & \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation.\allowbreak{}special\_\allowbreak{}orthogonal\_\allowbreak{}curve} \\*
Corollary~\ref{cor:all}: All parts together & Lean (conditional) & \texttt{Finite\penalty1000{}Rotation\penalty1000{}Projection\penalty1000{}Principle\penalty1000{}Translation.\allowbreak{}finite\_\allowbreak{}rotation\_\allowbreak{}projection\_\allowbreak{}and\_\allowbreak{}attainment} (proved in Lean given Evertse, Schlickewei and Schmidt (2002), Theorem~1.1) \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{window_large}{9}{%
  \ifstrequal{#1}{window_large_ratio}{9/14}{%
  \ifstrequal{#1}{window_small}{7}{%
  \ifstrequal{#1}{window_small_ratio}{7/11}{%
  \textbf{[MISSING VAL: #1]}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{window_large}{nine}{%
  \ifstrequal{#1}{window_small}{seven}{%
  \textbf{[MISSING WORD: #1]}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{window_large_ratio}{9/14}{%
  \ifstrequal{#1}{window_small_ratio}{7/11}{%
  \textbf{[MISSING RATIO: #1]}}}%
}